\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Pseudorandom functions in depth-3 majority circuits and a natural-proofs barrier at threshold depth 3 from ring-LWE},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{assumption}[theorem]{Assumption}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\rnd}[2]{\lfloor #1\rceil_{#2}}
\newcommand{\MAJ}{\mathrm{MAJ}}

\newcommand{\poly}{\mathrm{poly}}

\title{Pseudorandom functions in depth-3 majority circuits\\ and a natural-proofs barrier at threshold depth 3\\ from ring-LWE}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
One output bit of the pseudorandom function of Banerjee, Peikert and Rosen, $x\mapsto\lfloor a\prod_i s_i^{x_i}\rceil_2$ over $\mathbb{Z}[z]/(z^n+1)$ with $n$ a power of $2$, modulo a product of polynomially bounded primes $q_j\equiv1\pmod{2n}$, has, for every key, an explicit $\mathrm{MAJ}\circ\mathrm{MAJ}\circ\mathrm{MAJ}$ circuit of size polynomial in $n$, $k$ and the number of primes. With ring dimension $k^{1+\varepsilon}\le n\le k^{O(1)}$ for input length $k$ (so the size is polynomial in $k$) and a modulus-to-noise ratio of order $2^{\Theta(k\log n)}$ within the explicit bounds of Corollary~3.2, the family is a pseudorandom function under normal-form decision ring-LWE with Gaussian noise. Naor and Reingold, and Chen, Gollakota, Klivans and Meka, call pseudorandom functions in depth-3 threshold circuits open; a 2000 Krause--Lucks report states depth-3 circuits for the Naor--Reingold function, polynomial-size under a further number-theoretic assumption. Under sub-exponential ring-LWE with sub-exponentially many samples, this gives a natural-proofs barrier for polynomial-size depth-3 threshold circuits with polynomial weights, where Vardi and Shamir note none was known. The rounded inner product modulo $2^\ell$, for $2\le\ell\le\mathrm{poly}(n)$, is a polynomial-size $\mathrm{MAJ}\circ\mathrm{MAJ}$ circuit and a weak pseudorandom function under LWE with noise bound $B\le2^{\ell-1}n^{-\omega(1)}$.
\end{abstract}

\section{Introduction}

How shallow a threshold circuit can compute a pseudorandom function (PRF) has been asked since Naor and Reingold: their number-theoretic PRFs have polynomial-size threshold circuits of depth $5$, Krause and Lucks reduced the depth to $4$, PRFs ``cannot be evaluated in $\mathrm{TC}^0_2$'', and it is open ``whether there exist pseudo-random functions in $\mathrm{TC}^0_3$''~\cite[Sect.~4.2.1]{NR04}. Chen, Gollakota, Klivans and Meka call the question ``a longstanding open question in circuit complexity''~\cite[p.~24]{CGKM22}, and Vardi and Shamir note that no natural-proofs barrier is known for separating threshold depth $3$ from larger depths~\cite[p.~2]{VS20}. Here a threshold circuit is a layered circuit of gates $[\sum_iw_iy_i\ge\theta]$ (Section~\ref{sec:prelim}), and $\mathrm{TC}^0_d$ in the quotations means polynomial size and depth $d$. A PRF computed in a circuit class and secure against large enough distinguishers rules out, by the argument of Razborov and Rudich~\cite{RR97}, a broad kind of lower-bound proof against that class (natural proofs; Section~\ref{sec:natural}).

\emph{Idea.} Banerjee, Peikert and Rosen's ring function $F(x)=\rnd{a\prod_is_i^{x_i}}{p}$~\cite[Def.~5.1]{BPR12} (each coefficient rounded to $p$ levels, Section~\ref{sec:prelim}) becomes, in the Chinese-remainder slots of a modulus $Q=q_1\cdots q_t$ of small primes $q_j\equiv1\pmod{2n}$ (the $tn$ values of an element of $R_Q$ at the roots of $z^n+1$ modulo the $q_j$; Section~\ref{sec:depth3}), a subset sum of discrete logarithms~\cite[Sect.~5.2]{BPR12}, so every slot value is an affine combination of the outputs of one threshold layer; the inverse slot transform and the Chinese-remainder map are linear, so each coefficient of $a\prod_is_i^{x_i}$ is, modulo $Q$, one integer $T_l$ that is a weighted sum of the first layer's outputs plus a constant; and its rounding is a $\pm1$ combination of thresholds of $T_l$. The resulting depth-$3$ circuit has a $\pm1$ output gate, so the theorem of Goldmann, H{\aa}stad and Razborov, made explicit by Goldmann and Karpinski~\cite[Thm.~26]{GHR92}, \cite[Thm.~11]{GK98}, removes the large weights without adding a layer.

\paragraph{Results.} Theorem~\ref{thm:A} gives the depth-3 circuit with explicit upper bounds on gates and weights, and Corollary~\ref{cor:prf3} the PRF in $\MAJ\circ\MAJ\circ\MAJ$ circuits with $P_c(n,k)$ wires (polynomial in $k$ when $n\le k^{O(1)}$) for $n\ge k^{1+\varepsilon}$ and the modulus bounds stated there, with primes from Linnik's theorem (Lemma~\ref{lem:primes}). Section~\ref{sec:wprf} gives the depth-2 weak PRF, Section~\ref{sec:learn} the learning consequences, and Section~\ref{sec:natural} the barrier (Corollary~\ref{cor:nat}) and two consequences through~\cite{CGKM22} and~\cite{FLY21}.

\paragraph{Credit and priority.} The function, its security and its membership in $\mathrm{TC}^0$ through the slot representation are Banerjee, Peikert and Rosen's~\cite[Thms.~3.2, 5.3 and Sect.~5.2]{BPR12}; the weight removal is~\cite{GHR92,GK98}; writing a periodic function of one weighted sum as a $\pm1$ combination of thresholds is the telescoping technique used for periodic symmetric functions~\cite[p.~23]{SRK92}. The rounded inner product as a weak PRF is stated in~\cite[p.~18]{BIPSW18}, and Chen et al.\ build it as a one-hidden-layer ReLU network~\cite[Lemma~4.6]{CGKM22}. Corollary~\ref{cor:nat} is the argument of Razborov and Rudich~\cite[Thm.~4.1]{RR97}; what is new there is its input. Krause and Lucks state in a 2000 report that Naor and Reingold's function has depth-3 unweighted threshold circuits of quasi-polynomial size, and of polynomial size if ``a well believed number theoretic assumption'' holds, and that depth-2 unweighted threshold circuits contain no PRF; for both they cite a technical report listed as submitted, and they give no construction~\cite[p.~5]{KL00}. The same report relates distinguishers to natural proofs~\cite[Thm.~8]{KL00} but states no barrier for depth 3. Their 2001 papers~\cite{KL01a,KL01b} are the published forms, which we could not obtain; Naor and Reingold cite~\cite{KL01a} for depth $4$~\cite[Sect.~4.2.1]{NR04}, and the later works cited above describe the existence of a pseudorandom function in depth-3 threshold circuits as open. Beyond~\cite{KL00}, this note gives a different function, from ring-LWE, whose depth-3 circuits have polynomial size with no further assumption (the primes come from Linnik's theorem), with construction and proof, and the barrier with its parameters. To our knowledge, Corollaries~\ref{cor:prf3} and~\ref{cor:nat} are not stated before. All results of this note first appeared in version~1 (hexagon:2612.02968v1, 16 December 2026); versions~2 and~3 sharpen constants in Theorem~\ref{thm:A}(ii) and Lemmas~\ref{lem:primes} and~\ref{lem:qbpr}, and version~3 in the paragraph `Majority circuits in $\mathcal T_3$'.

\paragraph{Scope.} Security is against polynomial-time adversaries, except in Corollary~\ref{cor:nat}, which needs sub-exponential hardness; the moduli of the security statements are super-polynomial (in Theorem~\ref{thm:wprf} when $B\ge1$), and the assumptions are not reduced here to worst-case lattice problems in the form used. The key is part of the circuit: each key gives its own circuit (fixed-key complexity).

\section{Preliminaries}\label{sec:prelim}

\paragraph{Circuits.} A threshold gate computes $[\sum_i w_iy_i\ge\theta]$ with integer $w_i,\theta$, where $[P]\in\{0,1\}$ is the truth value of $P$. A threshold circuit is layered of depth $d$ if every gate of layer $j\le d$ reads only gates of layer $j-1$ (layer $0$: inputs and constant $1$); its size is its number of wires. A majority gate of odd fan-in $m$ computes $[\sum y_i\ge m/2]$. A $\MAJ\circ\MAJ$ (respectively $\MAJ\circ\MAJ\circ\MAJ$) circuit is a layered circuit of depth $2$ (respectively $3$) of majority gates, the output gate on top, whose wires may be repeated and whose bottom gates read literals $x_i$, $\neg x_i$ and constants; Lemma~\ref{lem:GK} turns integer weights into such repeated wires.

\begin{lemma}[{\cite[Thm.~26]{GHR92}, \cite[Thm.~11]{GK98}}]\label{lem:GK}
For every fixed $d\ge1$ there is a polynomial $P_d$ with the following property. Let $C$ be a depth-$d$ threshold circuit with $s$ wires whose weights and thresholds are integers of absolute value at most $W$, and whose output gate has weights in $\{-1,1\}$ and a threshold of absolute value at most $s$. Then a depth-$d$ majority circuit of the kind just described, with at most $P_d(s,\log_2(W+2))$ wires and computing the same function, can be computed from $C$ in time polynomial in $s\log_2(W+2)$.
\end{lemma}
\begin{proof}
For fixed $d$ this is~\cite[Thm.~26]{GHR92}, made explicit in~\cite[Thm.~11]{GK98}, whose construction (p.~13 there) gives $\poly(s,\log_2(W+2))$ wires and integer weights and thresholds bounded by $\poly(s,\log_2(W+2))$. Such a gate is a majority gate on repeated wires, negated inputs and constants ($-wy=w(1-y)-w$), and negated gate outputs are pushed down to literals by $\neg\MAJ(u_1,\dots,u_m)=\MAJ(\neg u_1,\dots,\neg u_m)$, $m$ odd, at most doubling each layer; constants needed by a gate of layer $j\ge2$ are supplied by constant gates of layer $j-1$, at most two per layer.
\end{proof}

\paragraph{PRFs, LWE and ring-LWE~\cite{Reg09,LPR13}.} A keyed family of functions $\{0,1\}^k\to\{0,1\}$, $k=k(n)$, is a \emph{PRF} if every probabilistic polynomial-time oracle algorithm (querying points of its choice: membership queries) has negligible advantage $|\Pr[A^f=1]-\Pr[A^\psi=1]|$ in $n$, $f$ from the family and $\psi$ uniformly random; a \emph{weak PRF} if this holds for algorithms that receive $\poly(n)$ pairs $(x_j,f(x_j))$ with independent uniform $x_j$. For $v\in\Z_q$ with representative $\bar v\in\{0,\dots,q-1\}$, $\rnd{v}{p}=\lfloor p\bar v/q+1/2\rfloor\bmod p$~\cite[Sect.~3]{BPR12}, coefficientwise on $R_q=R/qR$. A distribution $\chi$ on $\Z$ is \emph{$B$-bounded} if $\Pr[|e|>B]$ is negligible~\cite[Sect.~3.1]{BPR12}. \emph{Uniform-secret decision-LWE$_{n,q,\chi}$} asks to distinguish $\poly(n)$ samples $(a_i,\langle a_i,s\rangle+e_i)$, $a_i\in\Z_q^n$ uniform, $e_i\leftarrow\chi$, $s$ uniform, from uniform samples. For $R=\Z[z]/(z^n+1)$ and $\chi$ with independent $D_{\Z,r}$ coefficients ($D_{\Z,r}$ gives $x\in\Z$ probability proportional to $e^{-\pi x^2/r^2}$), \emph{normal-form decision-RLWE$_{n,Q,\chi}$} asks the same for $(a_i,a_is+e_i)\in R_Q^2$ with secret $s\leftarrow\chi$~\cite[Sect.~2.2]{BPR12}. A problem is \emph{hard} if every polynomial-time algorithm has negligible advantage. In words, LWE asks to tell noisy random linear equations $(a,\langle a,s\rangle+e)$ modulo $q$ from uniform pairs, and ring-LWE is its analog in $R_Q$.

\paragraph{Sampling.} Adversaries know the public parameters ($n$, $k$, the noise parameter $r$, a real number whose first $\poly(n)$ bits are computable in time $\poly(n)$, such as $r=\sqrt n\log_2n$ of Assumption~\ref{ass:i}, the moduli and the output coordinate). For $k\le n$ and $r\le n^c$, a key is sampled in time polynomial in $n$ and $\log_2Q$ within statistical distance negligible in $n$: each $D_{\Z,r}$ coefficient is cut off at $|e|\le rn$ (the rest has probability at most $2e^{-\pi n^2}$~\cite[Sect.~2.3]{Pei16}) and drawn by comparing $n^2$ uniform bits with nondecreasing approximations, within $2^{-n^2}$ and computed in time $\poly(n)$ from the first $\poly(n)$ bits of $r$, of its cumulative probabilities at the at most $2rn+1$ remaining values (the approximation and the rounding to $n^2$ bits change the distribution of a coefficient by statistical distance $O(rn\,2^{-n^2})$, negligible), and a uniform residue modulo $Q$ is a uniform $(n^2+\lceil\log_2Q\rceil)$-bit integer reduced modulo $Q$. So the family with keys sampled this way is a PRF whenever the family is.

\section{A ring-LWE pseudorandom function in depth 3}\label{sec:depth3}

Throughout this section $n$ is a power of $2$, $R=\Z[z]/(z^n+1)$, $q_1<\dots<q_t$ are distinct primes with $q_j\equiv1\pmod{2n}$, $Q=q_1\cdots q_t$, $p\ge2$ and $k\ge1$ are integers. For $a\in R_Q$ and $s_1,\dots,s_k\in R$ put $y(x)=a\prod_{i=1}^ks_i^{x_i}\in R_Q$ and $F(x)=\rnd{y(x)}{p}\in R_p$ for $x\in\{0,1\}^k$, and write $y_l(x)\in\{0,\dots,Q-1\}$ and $o_l(x)\in\Z_p$ for the $l$-th power-basis coefficients ($0\le l<n$).

\begin{theorem}\label{thm:A}
For every key $(a,s_1,\dots,s_k)$, $F$ is computed by a layered depth-$3$ threshold circuit with
\begin{enumerate}[(i)]
\item at most $t\,n\,(k(q_t-2)+1)$ gates in layer $1$, of the form $[S_{j,\sigma}(x)\ge v]$ with $S_{j,\sigma}$ a linear form in $x$ with non-negative integer coefficients at most $k(q_t-2)+1$;
\item at most $n^2p\,t\,(q_t-1)^2/2$ gates in layer $2$, of the form $[\Lambda_l\ge\theta']$ with $\Lambda_l$ a linear form in the outputs of layer $1$ whose coefficients are integers of absolute value less than $Q\,(q_t-1)^2/4$, and $\theta'$ an integer of absolute value less than $Q\,t\,n\,(q_t-1)^2/2$; for each $l$ one linear form $\Lambda_l$, defined in the proof, serves all layer-2 gates of that $l$;
\item $n\,p$ gates in layer $3$ with weights in $\{-1,1\}$, computing the indicators $[o_l(x)=\tau]$ for $0\le l<n$ and $\tau\in\Z_p$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Overview.} Layer 1 writes each slot value of $y(x)$, a function of one integer sum of discrete logarithms, as a sum of thresholds of that sum; layer 2 combines them linearly (inverse slot transform and Chinese remaindering) into an integer $T_l\equiv y_l\pmod Q$ and thresholds $T_l$; layer 3 reads off the rounding.

\emph{Slots.} Since $2n\mid q_j-1$ and $n$ is a power of $2$, the polynomial $z^n+1$ has $n$ distinct roots $\zeta_{j,1},\dots,\zeta_{j,n}$ in $\F_{q_j}$ (the elements of order $2n$), so evaluation $u\mapsto(u(\zeta_{j,\sigma}))_\sigma$ is a ring isomorphism $R_{q_j}\to\F_{q_j}^n$, and $R_Q\cong\prod_jR_{q_j}$. Let $\hat a_{j,\sigma}$ and $\hat s_{i,j,\sigma}$ be the slot values of $a$ and $s_i$. Then the slot value of $y(x)$ is $c_{j,\sigma}(x)=\hat a_{j,\sigma}\prod_i\hat s_{i,j,\sigma}^{x_i}$ in $\F_{q_j}$.

\emph{Layer 1.} Fix a generator $g_j$ of $\F_{q_j}^\times$ and put $Z_j=k(q_j-2)+1$. Let $L_{i,j,\sigma}\in\{0,\dots,q_j-2\}$ be the discrete logarithm of $\hat s_{i,j,\sigma}$ if it is nonzero, and $L_{i,j,\sigma}=Z_j$ if $\hat s_{i,j,\sigma}=0$; let $S_{j,\sigma}(x)=\sum_ix_iL_{i,j,\sigma}$. If no selected $\hat s_{i,j,\sigma}$ is zero, then $S_{j,\sigma}(x)\le k(q_j-2)<Z_j$ and $c_{j,\sigma}(x)=\hat a_{j,\sigma}g_j^{S_{j,\sigma}(x)}$; otherwise $S_{j,\sigma}(x)\ge Z_j$ and $c_{j,\sigma}(x)=0$. So $c_{j,\sigma}(x)=\varphi_{j,\sigma}(S_{j,\sigma}(x))$ with $\varphi_{j,\sigma}(v)=\hat a_{j,\sigma}g_j^{v}$ for $v<Z_j$ and $\varphi_{j,\sigma}(v)=0$ for $v\ge Z_j$, values read as integers in $\{0,\dots,q_j-1\}$, and
\[
c_{j,\sigma}(x)=\varphi_{j,\sigma}(0)+\sum_{v=1}^{Z_j}\bigl(\varphi_{j,\sigma}(v)-\varphi_{j,\sigma}(v-1)\bigr)\,[S_{j,\sigma}(x)\ge v].
\]
These are $Z_j\le k(q_t-2)+1$ gates per pair $(j,\sigma)$, at most $tn(k(q_t-2)+1)$ in all, with weights $L_{i,j,\sigma}\le Z_j$.

\emph{Layer 2.} Let $M_j=(\zeta_{j,\sigma}^l)_{\sigma,l}$ be the evaluation matrix over $\F_{q_j}$ (a Vandermonde matrix with distinct nodes, so invertible), and let $(M_j^{-1})_{l,\sigma}$ be read in the centered range $\{-\frac{q_j-1}2,\dots,\frac{q_j-1}2\}$ ($q_j$ is odd). The integer $Y_{j,l}=\sum_\sigma(M_j^{-1})_{l,\sigma}c_{j,\sigma}$ has $|Y_{j,l}|\le n(q_j-1)^2/2$ and is congruent to $y_l$ modulo $q_j$. Let $u_j\in\{-\frac{q_j-1}2,\dots,\frac{q_j-1}2\}$ be the inverse of $Q/q_j$ modulo $q_j$ and $E_j=(Q/q_j)u_j$, so $|E_j|\le Q(q_j-1)/(2q_j)<Q/2$; then $E_j\equiv1\pmod{q_j}$ and $E_j\equiv0\pmod{q_i}$ for $i\ne j$. Put $\bar T=Q\,t\,n\,(q_t-1)^2/2$. As $q_t-1$ is even, $\bar T/2=Q\cdot tn(q_t-1)^2/4$ is a multiple of $Q$, and the integer
\[
T_l=\frac{\bar T}2+\sum_{j=1}^tE_jY_{j,l},\qquad \Bigl|\sum_{j=1}^tE_jY_{j,l}\Bigr|\ \le\ Qn\sum_{j=1}^t\frac{(q_j-1)^3}{4q_j}\ <\ \frac{\bar T}2,
\]
satisfies $0<T_l<\bar T$ and $T_l\equiv y_l\pmod Q$. Indeed, modulo $q_j$ only the term $j$ of the sum survives, and it is $\equiv Y_{j,l}\equiv y_l$; so the sum is $\equiv y_l$ modulo every $q_j$, hence modulo $Q$, and adding the multiple $\bar T/2$ of $Q$ keeps this. Each term has $|E_jY_{j,l}|\le\frac{Q(q_j-1)}{2q_j}\cdot\frac{n(q_j-1)^2}2=Qn(q_j-1)^3/(4q_j)<Qn(q_t-1)^2/4$, so the sum of the $t$ terms is less than $\bar T/2$ in absolute value. Substituting the expansion of $c_{j,\sigma}$, $T_l$ is a constant $\kappa_l\in(0,\bar T)$ (the same expression with $\varphi_{j,\sigma}(0)\in\{0,\dots,q_j-1\}$ in place of $c_{j,\sigma}$, so the bounds above apply to it) plus a linear form $\Lambda_l$ in the layer-1 outputs with coefficients $E_j(M_j^{-1})_{l,\sigma}(\varphi_{j,\sigma}(v)-\varphi_{j,\sigma}(v-1))$, of absolute value at most $\frac{Q(q_j-1)}{2q_j}\cdot\frac{q_j-1}2\cdot(q_j-1)<Q(q_t-1)^2/4$, as $|\varphi_{j,\sigma}(v)-\varphi_{j,\sigma}(v-1)|\le q_j-1$. Reading the values $\varphi_{j,\sigma}(v)$ in the centered range as well would give $|Y_{j,l}|\le n(q_j-1)^2/4$ and, for $n\ge2$, halve $\bar T$, the thresholds and the layer-2 gate count; we keep the simpler ranges.

\emph{Layer 3.} Write $T_l=\rho Q+y_l$; then $0\le\rho<tn(q_t-1)^2/2$, as $T_l<\bar T$. For $\tau\in\{1,\dots,p-1\}$, $o_l=\tau$ holds if and only if $y_l\in[(\tau-\frac12)Q/p,(\tau+\frac12)Q/p)$, and $o_l=0$ if and only if $y_l\in[0,\frac{Q}{2p})\cup[(p-\frac12)Q/p,Q)$. So, as a function of the integer $T_l\in[0,\bar T)$, $o_l$ changes value between $T-1$ and $T$ only at $T=\rho Q+\lceil(\tau'-\frac12)Q/p\rceil$ with $1\le\tau'\le p$, or at a multiple $T=(\rho+1)Q$ of $Q$ when $Q<2p$, which is then $\rho Q+\lceil(p-\frac12)Q/p\rceil$. Hence each indicator $[o_l=\tau]$ is the indicator of the union of its nonempty maximal runs, which are disjoint, pairwise non-adjacent integer intervals whose endpoints other than $0$ and $\bar T$ lie in the set $\Theta_l=\{\rho Q+\lceil(\tau'-\frac12)Q/p\rceil:\ 0\le\rho<tn(q_t-1)^2/2,\ 1\le\tau'\le p\}$, of size at most $p\,tn(q_t-1)^2/2$. Layer 2 consists of the gates $[T_l\ge\theta]$ with $\theta\in\Theta_l$, $\theta<\bar T$ and $0\le l<n$ (every element of $\Theta_l$ is positive and at most $\bar T$), written as $[\Lambda_l\ge\theta']$ with $\Lambda_l=T_l-\kappa_l$ (the linear form of the paragraph on layer 2) and $\theta'=\theta-\kappa_l$, an integer with $|\theta'|<\bar T$: at most $np\cdot tn(q_t-1)^2/2=n^2pt(q_t-1)^2/2$ gates. An interval $[\alpha,\beta)$ contributes $[T_l\ge\alpha]-[T_l\ge\beta]$ (a term with $\alpha=0$ is the constant $1$, and $[T_l\ge\bar T]$ is the constant $0$). Since the intervals are disjoint, the sum of these terms is $[o_l=\tau]\in\{0,1\}$; as the intervals are non-adjacent, each gate $[T_l\ge\theta]$ occurs in at most one term. The output gate is $[\sum\pm[T_l\ge\theta]\ge 1-c]$, $c\in\{0,1\}$ the constant part, with weights $\pm1$.
\end{proof}

For one output bit and $p=2$ only the gates of one coefficient $l$ are needed: at most $tn(k(q_t-2)+1)$ gates in layer $1$, at most $tn(q_t-1)^2$ in layer $2$ (the set $\Theta_l$ of the proof has at most $p\,tn(q_t-1)^2/2$ elements, and $p=2$; Theorem~\ref{thm:A}(ii) counts these gates for all $n$ values of $l$), and one output gate $[o_l=1]$, that is $[Q/4\le y_l<3Q/4]$.

\begin{corollary}\label{cor:prf3}
Let $c\ge1$, $\varepsilon>0$, $1\le r=r(n)\le n^c$, and let $\chi$ be the distribution on $R$ whose power-basis coefficients are independent samples of $D_{\Z,r}$. Suppose $q_t\le(nk)^c$, $t\le(nk)^c$, $p=2$, $n\ge k^{1+\varepsilon}$, $\log_2Q\le c\,k\log_2(nk)$ and
\[
Q\ \ge\ 2k\bigl(r\sqrt n\cdot\omega(\sqrt{\log n})\bigr)^k\cdot n^{\omega(1)}.
\]
Fix $l\in\{0,\dots,n-1\}$ and let $F^{(l)}_{a,s}(x)=o_l(x)\in\{0,1\}$ be one output bit.
\begin{enumerate}[(i)]
\item There is a polynomial $P_c$ with non-negative coefficients, depending only on $c$, such that for every key $F^{(l)}_{a,s}$ is computed by an explicit $\MAJ\circ\MAJ\circ\MAJ$ circuit (negated literals and constants allowed) with at most $P_c(n,k)$ wires.
\item With $a\in R_Q$ uniform and $s_1,\dots,s_k\leftarrow\chi$ independent, the family $\{F^{(l)}_{a,s}\}$ is a PRF (security parameter $n$, membership queries) if normal-form decision-RLWE$_{n,Q,\chi}$ is hard.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The circuit of Theorem~\ref{thm:A} for one output bit has at most $tnkq_t$ gates in layer $1$, each with $k$ wires, at most $tn(q_t-1)^2$ gates in layer $2$, each reading all of layer $1$, and one output gate with weights $\pm1$ and threshold $1$ (for $p=2$ the runs of $[o_l=1]$ do not start at $0$), at most $s$. So it has $s\le\poly_c(n,k)$ wires, and its weights and thresholds are integers of absolute value at most $W=Qtnq_t^2+kq_t\le q_t^{t+2}tn+kq_t$: those of layer $1$ are at most $k(q_t-2)+1<kq_t$, those of layer $2$ are below $Qtn(q_t-1)^2/2<Qtnq_t^2$. Hence $\log_2(W+2)\le\poly_c(n,k)$. Lemma~\ref{lem:GK} with $d=3$ gives the explicit majority circuit with $\poly_c(n,k)$ wires.

(ii) Banerjee, Peikert and Rosen prove that for $\chi$ as above and any integer $q\ge p\cdot k(r\sqrt n\cdot\omega(\sqrt{\log n}))^k\cdot n^{\omega(1)}$ the family $x\mapsto\rnd{a\prod_is_i^{x_i}}{p}$ is pseudorandom if normal-form decision-RLWE$_{n,q,\chi}$ is hard~\cite[Thm.~5.3 and Sect.~2.2]{BPR12}; no primality of $q$ is required. Take $q=Q$, $p=2$; one coordinate of a uniformly random function into $R_2$ is a uniformly random Boolean function.
\end{proof}

\begin{lemma}[Primes]\label{lem:primes}
There are absolute constants $C_0,L$ such that for all $n,t\ge1$ the $t$ least primes $q\equiv1\pmod{2n}$ with $q>2nt$ are all below $C_0(16n^2t)^L$.
\end{lemma}

\begin{proof}
By Linnik's theorem~\cite{Lin44}, in the form stated in~\cite[Thm.~2.2]{DKSS08}, there are absolute constants $C_0,L$ such that for coprime $d,m$ the least prime $p\equiv d\pmod m$ is below $C_0m^L$. By Bertrand's postulate there is a prime $r$ with $4nt-2n+1<r<2(4nt-2n+1)$ (here $4nt-2n+1\ge2n+1\ge3$); let $m=2nr\le2n(8nt-4n+1)=16n^2t-8n^2+2n<16n^2t$. The $t$ residues $d_i=1+2n(t+i)$, $0\le i\le t-1$, are distinct, lie in $(2nt,r)$, are $\equiv1\pmod{2n}$ and are coprime to $m$: $d_i\equiv1\pmod{2n}$ makes $d_i$ coprime to $2n$; $d_i$ is coprime to $r$ as $0<d_i<r$ and $r$ is prime; and $2nt<d_0\le d_i\le1+2n(2t-1)=4nt-2n+1<r$. The least prime $p_i\equiv d_i\pmod m$ satisfies $p_i\equiv1\pmod{2n}$, $p_i\ge d_i>2nt$ and $p_i<C_0m^L$, and the $p_i$ are distinct.
\end{proof}

So for $t\le(nk)^c$ and $nk\ge2$ the primes can be chosen with $q_t\le(nk)^{c'}$, $c'$ depending only on $c$; they are found in time polynomial in $nk$ by testing the integers below that bound. If $r\le n^c$ and $k\ge\log_2n$, and $t$ is the least integer with $t\log_2(2n)$ at least the base-2 logarithm of the lower bound on $Q$ (with $\omega(\sqrt{\log n})$ and $n^{\omega(1)}$ read as $\log_2n$ and $n^{\log_2n}$), then, as every prime exceeds $2nt$, these primes meet all hypotheses of Corollary~\ref{cor:prf3} on $q_t$, $t$ and $Q$ for all large $n$, with a constant depending only on $c$ in place of $c$.

\begin{remark}\label{rem:dim}
The proof of Corollary~\ref{cor:prf3} does not use $n\ge k^{1+\varepsilon}$ (only $k\le\poly(n)$) or the upper bound on $\log_2Q$; they keep the assumption plausible. Some bound of $k$ in terms of $n$ is needed: for $n\ge8$ with the factors $\omega(\sqrt{\log n})$ and $n^{\omega(1)}$ at least $1$, and $k\ge10n/\log_2n$, the lower bound on $Q$ gives $\log_2Q\ge2n+2\log_2r+3\log_2n+8$, and then a nonzero $(u,w)\in R^2$ with $ua+w\equiv0\pmod Q$ of length at most $2^n\sqrt n\,Q^{1/2}$, found in time polynomial in $n$ and $\log_2Q$ by the algorithm of Lenstra, Lenstra and Lov\'asz~\cite[Prop.~1.11]{LLL82} (their (1.9) even gives length $2^{(2n-1)/4}Q^{1/2}$; we keep the rounder bound), makes the constant coefficient of $ub$ small for $b=as+e$ and not for uniform $b$ (for which it is uniform on a subgroup of $\Z_Q$ of step at most $2^n\sqrt n\,Q^{1/2}$, as $u\not\equiv0\pmod Q$), which breaks the assumption from one sample when $\log_2Q\le\poly(n)$. With $n\ge k^{1+\varepsilon}$, $r\le n^c$ and $\log_2Q\le ck\log_2(nk)$ the ratio $Q/r$ is $2^{\Theta(k\log n)}=2^{O(n^{1/(1+\varepsilon)}\log n)}$.
\end{remark}

\section{A weak pseudorandom function in depth 2}\label{sec:wprf}

Throughout this section $n$ is the security parameter, $\ell=\ell(n)$ is an integer with $2\le\ell\le\poly(n)$, $q=2^\ell$ and $N=n\ell$. An input $x\in\{0,1\}^N$, indexed as $x_{i,b}$ ($1\le i\le n$, $0\le b<\ell$), is read as $a\in\Z_q^n$ with $a_i=\sum_bx_{i,b}2^b$; this is a bijection, so uniform $x$ gives uniform $a$. For $s\in\Z_q^n$ let
\[
F_s(x)=\rnd{\langle a,s\rangle}{2}=[\,q/4\le v<3q/4\,],\qquad v=\langle a,s\rangle\bmod q\in\{0,\dots,q-1\}.
\]

\begin{theorem}\label{thm:wprf}
Let $\chi$ be an efficiently sampleable $B$-bounded distribution over $\Z$ with $q\ge2B\cdot n^{\omega(1)}$, and let the key $s\in\Z_q^n$ be uniform.
\begin{enumerate}[(a)]
\item If uniform-secret decision-LWE$_{n,q,\chi}$ is hard, then $\{F_s\}$ is a weak PRF.
\item For every key, with $c_{i,b}=2^bs_i\bmod q\in\{0,\dots,q-1\}$ and $S(x)=\sum_{i,b}c_{i,b}x_{i,b}$,
\[
F_s(x)=\Bigl[\sum_{r=0}^{N-1}\bigl([S(x)\ge rq+q/4]-[S(x)\ge rq+3q/4]\bigr)\ge1\Bigr],
\]
a depth-$2$ threshold circuit with $2N$ bottom gates (each reading all $N$ inputs, with weights less than $2^\ell$) and one output gate with weights $\pm1$ and threshold $1$.
\item There is a polynomial $P$ such that for every key $F_s$ is computed by an explicit $\MAJ\circ\MAJ$ circuit (negated literals and constants allowed) with at most $P(N)$ wires.
\end{enumerate}
\end{theorem}

\begin{proof}
(b) Since $\langle a,s\rangle=\sum_{i,b}x_{i,b}2^bs_i\equiv S(x)\pmod q$, we have $v=S\bmod q$. As $0\le S\le N(q-1)<Nq$, write $S=rq+v$ with $0\le r<N$; then $F_s=1$ if and only if $S\in[rq+q/4,\,rq+3q/4)$ for this $r$. These $N$ intervals are disjoint ($q/4$ is an integer since $\ell\ge2$), and $[\alpha\le S<\beta]=[S\ge\alpha]-[S\ge\beta]$, so the sum in (b) is $0$ or $1$ and equals $F_s(x)$.

(c) The circuit of (b) has $s=2N\cdot N+2N$ wires, weights and thresholds at most $W=Nq\le 2^{\poly(n)}$, and an output gate with weights $\pm1$ and threshold $1$. Lemma~\ref{lem:GK} with $d=2$ gives the claim, as $\log W\le\ell+\log N$ and $n\le N$.

(a) Uniform $x$ gives uniform $a$, so $m$ examples $(x_j,F_s(x_j))$ are, after the bijection, $m$ samples of decision-LWR$_{n,q,2}$, which is at least as hard as decision-LWE$_{n,q,\chi}$ for $q\ge2B\cdot n^{\omega(1)}$~\cite[Thm.~3.2]{BPR12}. The uniform LWR distribution on $\Z_q^n\times\Z_2$ (with $\rnd{u}{2}$ uniform for uniform $u$, as $q$ is even) differs from $m$ examples of a random function only when two of the $a_j$ coincide, with probability at most $\binom m22^{-N}$.
\end{proof}

For $B\ge1$, Theorem~\ref{thm:wprf}(a) has content only for $\ell<2n+2\log_2B+3\log_2n+8$, beyond which the attack of Remark~\ref{rem:dim} on $2n$ samples breaks LWE; we read it with $\ell\le n^{1-\varepsilon}$. $\{F_s\}$ is not a PRF against membership queries: on inputs with $x_{i,b}=0$ for $b<\ell-1$, $F_s(x)=\sum_ix_{i,\ell-1}s_i\bmod2$ is linear.

\emph{Least depth.} For input length $N$ that tends to infinity and is at most polynomial in $n$, functions of $O(1)$ halfspaces are learnable under the uniform distribution to any constant accuracy in polynomial time~\cite[Thm.~1]{KOS02}, hence not weak PRFs~\cite[Prop.~12]{BR17}; in particular no single threshold gate is one~\cite[p.~38]{BR17}. Karchmer proves that no encoded-input weak PRF is evaluated by a $\MAJ\circ\mathrm{THR}$ circuit~\cite[Thm.~1.7]{Kar24}; there the circuit takes key and input together, which he distinguishes from fixed-key complexity~\cite[Sect.~7.1]{Kar24}, so it does not bear on Theorem~\ref{thm:wprf}.

\section{Hardness of learning}\label{sec:learn}

A learner for a class $\mathcal C_N$ of Boolean functions on $\{0,1\}^N$ has \emph{approximation error} $\delta$ if, given access to $f\in\mathcal C_N$, it outputs a predictor $h$ with $\Pr[h(x)\ne f(x)]\le\delta$ for uniform $x$, the probability also over the learner's coins and examples~\cite[Sect.~6.1]{BR17}. If a learner of size $t$ (counting one evaluation of its predictor) with approximation error $\frac12-\gamma$ exists for a class containing a family, then the family is not a $(t+O(N),\gamma-t2^{-N})$-PRF, or weak PRF if the learner uses only random examples~\cite[Prop.~12]{BR17}.

\begin{corollary}\label{cor:learn}
(a) Let $\ell,q,N,\chi,B$ be as in Theorem~\ref{thm:wprf} and $P$ the polynomial of Theorem~\ref{thm:wprf}(c). If a polynomial-time learner from uniform random examples has approximation error at most $\frac12-1/\poly(N)$ for the functions of $\MAJ\circ\MAJ$ circuits with at most $P(N)$ wires, then uniform-secret decision-LWE$_{n,q,\chi}$ is not hard.
(b) Let $k=\lfloor\sqrt n\rfloor$ and let the parameters satisfy Corollary~\ref{cor:prf3} with constant $c$. If a polynomial-time learner with membership queries has approximation error at most $\frac12-1/\poly(k)$ for the functions of $\MAJ\circ\MAJ\circ\MAJ$ circuits with at most $P_c((k+1)^2,k)$ wires on $\{0,1\}^k$, then normal-form decision-RLWE$_{n,Q,\chi}$ is not hard.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:wprf}(c), respectively Corollary~\ref{cor:prf3}(i) with $k^2\le n<(k+1)^2$, the family lies in the class, and the learner gives a distinguisher with advantage at least $1/\poly-\poly\cdot2^{-N}$, respectively $1/\poly-\poly\cdot2^{-\lfloor\sqrt n\rfloor}$~\cite[Prop.~12]{BR17}, contrary to Theorem~\ref{thm:wprf}(a), respectively Corollary~\ref{cor:prf3}(ii).
\end{proof}

Related results: distribution-free hardness for depth-2 majority circuits from lattice problems~\cite[Thm.~1.3]{KS09}, the quantum hardness of learning shallow classical circuits~\cite{AGS21}, one-hidden-layer ReLU networks under the uniform distribution from learning with rounding at polynomial moduli~\cite[Cor.~5.3]{CGKM22}, and constant-depth threshold circuits with membership queries from factoring~\cite{Kha93}.

\section{A natural-proofs barrier at depth 3}\label{sec:natural}

In this section $k=N$, $p=2$, $l$ is fixed and $F=F^{(l)}_{a,s}$; $Q$ is odd. For an oracle circuit $A$ let $\mathrm{Adv}_F(A)=|\Pr[A^{F}=1]-\Pr[A^{\psi}=1]|$, with $a\in R_Q$ uniform, $s_1,\dots,s_N\leftarrow\chi$ and $\psi$ a uniformly random function $\{0,1\}^N\to\{0,1\}$, and let $\varepsilon(T',M)$ be the largest advantage of a circuit with $T'$ gates in distinguishing $M$ samples of normal-form decision-RLWE$_{n,Q,\chi}$ from uniform.

\begin{lemma}[Security loss at $M$ queries]\label{lem:qbpr}
There is a polynomial $P_0$ such that for every $r\ge1$ and $\vartheta\ge1$, with $B=N(r\sqrt n\,\vartheta)^N/\sqrt n$, every oracle circuit $A$ with $T$ gates whose oracle gates query fixed points (the same point at each oracle gate on every run), at most $M$ of them, satisfies
\begin{align*}
\mathrm{Adv}_F(A)\ \le\ {}&2N\cdot\varepsilon\bigl(T+M\cdot P_0(n,N,\log_2Q),\,M\bigr)+\frac{4M\lfloor B\rfloor}{Q}+\frac{M}{2Q}\\
&+\min\Bigl(\frac{2^NN(N+3)}4,\,MN(N+1)\Bigr)\,n\,e^{-\pi\vartheta^2}.
\end{align*}
\end{lemma}

In the proof, $B$ bounds every coefficient of the error between the exact products $a\prod_is_i^{x_i}$ and the noisy products of~\cite[Def.~5.4]{BPR12}, off an event whose probability is at most the last term of the bound.

\begin{proof}
We make the proof of~\cite[Thms.~5.2, 5.3]{BPR12} explicit: the exact products are replaced by noisy ones, whose noise the rounding hides except at a few residues, and the noisy products by random ones, level by level. Write $G(x)=a\prod_is_i^{x_i}$, so $F(x)=\rnd{G(x)_l}{2}$. As in~\cite[Def.~5.4]{BPR12}, draw independent $e_{x'}\leftarrow\chi$ for the strings $x'$ of length less than $N$ and put $\tilde G=a$ at the empty string and $\tilde G(x',x_i)=\tilde G(x')s_i^{x_i}+x_ie_{x'}$; then $\tilde G(x)-G(x)=\sum_{i:\,x_i=1}e_{x_1\cdots x_{i-1}}\prod_{j>i}s_j^{x_j}$~\cite[proof of Lemma~5.5]{BPR12}.

\emph{Error growth.} For fixed $u\in R$ and $s\leftarrow\chi$, each coefficient of $us$ is $\langle v,s\rangle$ with $v$ a signed permutation of the coefficients of $u$; the coefficient vector of $s$ is subgaussian with parameter $r$~\cite[Sect.~2.3]{Pei16}, so $|\langle v,s\rangle|\le\vartheta r\|u\|$ except with probability $2e^{-\pi\vartheta^2}$. By induction, every coefficient of a product of $K$ independent samples of $\chi$ is at most $\vartheta r(\vartheta r\sqrt n)^{K-1}=(r\sqrt n\,\vartheta)^K/\sqrt n$ in absolute value, except with probability $2nKe^{-\pi\vartheta^2}$. For the queried $x$, consider the products $e_{x_1\cdots x_{i-1}}\prod_{j>i}s_j^{x_j}$ with $x_i=1$, each of at most $N$ samples; let FAIL be the event that one of them has a coefficient of absolute value above $(r\sqrt n\,\vartheta)^N/\sqrt n$. For one $x$ of weight $w$ these are $w$ products of $1,2,\dots,w$ samples, which fail with probability at most $2n(1+\dots+w)e^{-\pi\vartheta^2}\le nN(N+1)e^{-\pi\vartheta^2}$. Over all $x$, the distinct products are indexed by $i$, a prefix $x_1\cdots x_{i-1}$ ($2^{i-1}$ choices) and a suffix $x_{i+1}\cdots x_N$ ($2^{N-i}$ choices), and such a product has $1$ plus the weight of the suffix samples; summed over the suffixes this is $2^{N-i}(1+(N-i)/2)$, and summed over $i$ and the prefixes $2^{N-1}\sum_{i=1}^N(1+\frac{N-i}2)=2^{N-1}N(N+3)/4$. A product of $K$ samples fails with probability at most $2nKe^{-\pi\vartheta^2}$, so a union bound over the distinct products gives $2n\cdot2^{N-1}N(N+3)/4\cdot e^{-\pi\vartheta^2}=2^NN(N+3)\,n\,e^{-\pi\vartheta^2}/4$, and a union bound over the at most $M$ queried points, with $nN(N+1)e^{-\pi\vartheta^2}$ for each, gives $MN(N+1)\,n\,e^{-\pi\vartheta^2}$. So $\Pr[\mathrm{FAIL}]\le\min\bigl(2^NN(N+3)/4,\,MN(N+1)\bigr)\,n\,e^{-\pi\vartheta^2}$, and off FAIL, for every queried $x$ (all of them at once), the error sum $\sum_{i:\,x_i=1}e_{x_1\cdots x_{i-1}}\prod_{j>i}s_j^{x_j}$ computed in $R$, an integer representative of $\tilde G(x)-G(x)$, has every coefficient in $[-B,B]$.

\emph{Bad residues.} Call $v\in\Z_Q$ \emph{bad} if $v-\lfloor B\rfloor,\dots,v+\lfloor B\rfloor$ do not all have the same rounding $\rnd{\cdot}{2}$. The rounding changes value at two places of the cycle $\Z_Q$, between $a-1$ and $a$ for $a\in\{\lceil Q/4\rceil,\lceil3Q/4\rceil\}$ read modulo $Q$, and the window around $v$ contains such a pair only if $a-\lfloor B\rfloor\le v\le a-1+\lfloor B\rfloor$ modulo $Q$; so at most $4\lfloor B\rfloor$ residues are bad (if $2\lfloor B\rfloor+1\ge Q$, then $Q\le4\lfloor B\rfloor$). Off FAIL, at a queried $x$, $G(x)_l\equiv\tilde G(x)_l-\nu\pmod Q$ for an integer $\nu$ with $|\nu|\le\lfloor B\rfloor$ (a coefficient of the error sum above), so if $\tilde G(x)_l$ is not bad, $G(x)_l$ and $\tilde G(x)_l$ round alike.

\emph{The four games.} Let $H_0$ answer each query $x$ of $A$ by $F(x)$; $H_1$ by $\rnd{\tilde G(x)_l}{2}$; $H_2$ as $H_1$ with a uniformly random $U:\{0,1\}^N\to R_Q$ in place of $\tilde G$; and $H_3$ by $\psi$. Write $\Pr[H_0=1]$ for the probability that $A$ outputs $1$ in game $H_0$, and so on, so that $\mathrm{Adv}_F(A)=|\Pr[H_0=1]-\Pr[H_3=1]|$. For $V\in\{\tilde G,U\}$ let $\mathrm{BAD}(V)$ be the event that $V(x)_l$ is bad for some queried $x$. Let $\eta$ be the largest advantage of a circuit with $T+M\cdot\poly(n,N,\log Q)$ gates (the factor $\poly(n,N,\log Q)$ can be $O(\log Q)$: it pays for rounding a value of $\Z_Q$ and testing it for badness at each query point) that is given the values at the fixed query points of $A$ (at most $M$ of them) on designated input wires in telling $\tilde G$ from $U$.
\begin{itemize}[label=$\bullet$]
\item $H_0$ and $H_1$: couple key, errors and coins. Since only queried points are answered, by the last sentence of the previous step $H_0$ and $H_1$ give the same answers off $\mathrm{FAIL}\cup\mathrm{BAD}(\tilde G)$, so $|\Pr[H_0=1]-\Pr[H_1=1]|\le\Pr[\mathrm{FAIL}]+\Pr[\mathrm{BAD}(\tilde G)]$.
\item $H_1$ and $H_2$: running $A$ with each oracle gate replaced by the rounded value at its point is such a circuit, so $|\Pr[H_1=1]-\Pr[H_2=1]|\le\eta$.
\item $\mathrm{BAD}$: as the queried points form a fixed set, the circuit that outputs $1$ if some queried value is bad is also such a circuit, and its advantage is $|\Pr[\mathrm{BAD}(\tilde G)]-\Pr[\mathrm{BAD}(U)]|$; so $\Pr[\mathrm{BAD}(\tilde G)]\le\Pr[\mathrm{BAD}(U)]+\eta$. For uniform $U$ the at most $M$ values $U(x)_l$ are uniform in $\Z_Q$, so $\Pr[\mathrm{BAD}(U)]\le4M\lfloor B\rfloor/Q$ by a union bound.
\item $H_2$ and $H_3$: for odd $Q$ a uniform residue rounds to $1$ with probability $\frac12\pm\frac1{2Q}$, independently at distinct points, so $|\Pr[H_2=1]-\Pr[H_3=1]|\le M/(2Q)$.
\end{itemize}

\emph{Adding up.} By the triangle inequality,
\[
\mathrm{Adv}_F(A)\le\bigl(\Pr[\mathrm{FAIL}]+\Pr[\mathrm{BAD}(U)]+\eta\bigr)+\eta+\frac M{2Q}\le2\eta+\frac{4M\lfloor B\rfloor}Q+\Pr[\mathrm{FAIL}]+\frac M{2Q}.
\]
Finally $\eta\le N\cdot\varepsilon(T+M\cdot P_0(n,N,\log_2Q),M)$ by the hybrid over the $N$ levels of~\cite[proof of Thm.~5.6]{BPR12}: at level $i$ a fresh normal-form RLWE sample $(a_{x'},b_{x'})$ with secret $s_i$ (or a uniform pair) answers $(x',0)$ by $a_{x'}$ and $(x',1)$ by $b_{x'}$, one sample for each queried prefix $x'$ of length $i-1$, so at most $M$ samples; the circuit builds the values at the other levels from the errors $e_{x'}$, the uniform values of earlier levels and the later $s_j$, which it fixes in advance by averaging over these random choices.
\end{proof}

Following Razborov and Rudich~\cite[Sect.~2]{RR97}, a property $(C_N)$, $C_N$ a set of Boolean functions on $\{0,1\}^N$, is \emph{P/poly-natural} if it contains a property $(C^*_N)$ such that, for some constants $a_1,b_1>0$ and all sufficiently large $N$, membership in $C^*_N$ of a function given by its truth table of length $2^N$ is decided by circuits with at most $2^{b_1N}$ gates, and $|C^*_N|\ge2^{-a_1N}2^{2^N}$. It is \emph{useful against} a class $\Lambda$ if every sequence $(f_N)$ with $f_N\in C_N$ for infinitely many $N$ lies outside $\Lambda$. In words, $C^*_N$ holds at least a $2^{-a_1N}$ fraction of all truth tables and is recognized by circuits of size polynomial in the truth-table length, and usefulness says that holding the property for infinitely many $N$ certifies that a sequence is outside $\Lambda$. Let $\mathcal T_3[S]$ be the set of functions on $\{0,1\}^N$ computed by layered depth-$3$ threshold circuits in the sense of~\cite[Sect.~2]{VS20} (every gate, the output included, computes $[w^{\mathsf T}y+b>0]$ with integer weights) with at most $S$ nonzero weights, all weights and biases of absolute value at most $S$; and $\mathcal T_3$ the class of sequences $(f_N)$ with $f_N\in\mathcal T_3[N^c]$ for some $c$ and all large $N$.

\emph{Majority circuits in $\mathcal T_3$.} A layered $\MAJ\circ\MAJ\circ\MAJ$ circuit with $S\ge1$ wires lies in $\mathcal T_3[S]$: a majority gate of odd fan-in $\mu\le S$ (wires from literals and constants both count) is $[\sum_hy_h-(\mu-1)/2>0]$; a negated literal $1-x_h$ and constants move into the bias, which is then $-\frac{\mu-1}2$ plus the number of wires from negated literals and from constants equal to $1$, a number between $0$ and $\mu$, so the bias lies in $[-\frac{\mu-1}2,\frac{\mu+1}2]$ and its absolute value is at most $\frac{S+1}2\le S$ (as $S\ge1$); each weight is the number of wires from an input (a variable, or a gate of the layer below) minus the number of wires from its negation (at the bottom layer only), so of absolute value at most $\mu\le S$; and there are at most $S$ nonzero weights, at most one for each pair of a gate and an input it reads.

\begin{assumption}[Sub-exponential ring-LWE, SR\,{$[\varepsilon_0]$}]\label{ass:i}
Let $\varepsilon_0\in(0,\frac12)$. For a constant $\kappa\ge4$ and an integer $N\ge2$, the parameters $P_\kappa(N)$, used at input length $N$, are: $n$ the least power of $2$ with $n\ge(\kappa N)^{1/\varepsilon_0}$, $r=\sqrt n\,\log_2n$, $\chi$ with independent $D_{\Z,r}$ coefficients, $t=\lceil\kappa N\rceil$, and $q_1<\dots<q_t$ the $t$ least primes with $q_j\equiv1\pmod{2n}$ and $q_j>2nt$, $Q=q_1\cdots q_t$. The assumption is: for every constant $\kappa\ge4$ there is $N_0$ such that for every $N\ge N_0$, no circuit with at most $2^{n^{\varepsilon_0}}$ gates, given any number of samples of normal-form decision-RLWE$_{n,Q,\chi}$ at $P_\kappa(N)$ with one secret (at most its number of gates), distinguishes them from as many uniform samples with advantage at least $2^{-n^{\varepsilon_0}}$.
\end{assumption}

At $P_\kappa(N)$ the modulus-to-noise ratio is $2^{\Theta(N\log N)}=2^{\Theta(n^{\varepsilon_0}\log n)}$, sub-exponential in $n$.

\begin{corollary}[Natural-proofs barrier at depth 3]\label{cor:nat}
Assume SR$[\varepsilon_0]$. There is a constant $c_1=c_1(\varepsilon_0)$ such that for all constants $a_1,b_1>0$, every $c\ge c_1$ and every property $(C^*_N)$ decided by circuits with at most $2^{b_1N}$ gates and with $|C^*_N|\ge2^{-a_1N}2^{2^N}$, for all sufficiently large $N$ the set $C^*_N$ contains a function in $\mathcal T_3[N^c]$. Consequently:
\begin{enumerate}[(i)]
\item no P/poly-natural property is useful against $\mathcal T_3$ or any class containing it;
\item for every $k'>3$, no proof that a function of polynomial-size depth-$k'$ threshold circuits has no polynomial-size depth-$3$ threshold circuits (with polynomially bounded weights, or without a weight bound) consists in exhibiting a P/poly-natural property useful against the depth-$3$ class.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Idea.} A large, efficiently decidable set of truth tables that misses every function of $\mathcal T_3[N^c]$ would distinguish $F$ from a random function; Lemma~\ref{lem:qbpr} turns that into a distinguisher for ring-LWE.

Fix $a_1,b_1$, $c\ge c_1$, and put $\kappa=\max(a_1,b_1)+4$. At $P_\kappa(N)$, for large $N$, $n\le N^{1/\varepsilon_0+1}$, $t\le N^2$ and, by Lemma~\ref{lem:primes}, $q_t\le C_0(16n^2t)^L\le n^{3L+1}$ (as $t\le\kappa N+1<(\kappa N)^2\le(\kappa N)^{1/\varepsilon_0}\le n$). By Theorem~\ref{thm:A} the circuit for $F$ then has at most $N^{c'}$ wires and weights and thresholds of absolute value at most $q_t^{t+2}tn\le2^{N^{c'}}$, with $c'$ depending only on $\varepsilon_0$ and $L$, so by Lemma~\ref{lem:GK} and the paragraph `Majority circuits in $\mathcal T_3$' before Assumption~\ref{ass:i}, $F\in\mathcal T_3[N^{c_1}]\subseteq\mathcal T_3[N^c]$ for large $N$, with $c_1$ depending only on $\varepsilon_0$.

Take $\vartheta=\sqrt{\kappa N}$ and $M=2^N$ in Lemma~\ref{lem:qbpr}. Then the last term of Lemma~\ref{lem:qbpr} is at most $n2^NN(N+3)e^{-\pi\kappa N}/4\le2^{-\kappa N}$ for large $N$. As $r\sqrt n\,\vartheta=n\log_2n\sqrt{\kappa N}$,
\[
\log_2B=\log_2N+N\log_2n+N\log_2\log_2n+\tfrac N2\log_2(\kappa N)-\tfrac12\log_2n,
\]
so $\kappa N+\log_2(5\cdot2^NB)=(\kappa+1)N+N\log_2n+\frac N2\log_2(\kappa N)+O(N\log\log n)$. As every prime exceeds $n$, $\log_2Q\ge\kappa N\log_2n$, and the difference $\log_2Q-\kappa N-\log_2(5\cdot2^NB)$ is at least $(\kappa-1)N\log_2n-(\kappa+1)N-\frac N2\log_2(\kappa N)-O(N\log\log n)\ge(3-\frac{\varepsilon_0}2)N\log_2n-(\kappa+1)N-O(N\log\log n)$, using $\kappa\ge4$ and $\log_2(\kappa N)\le\varepsilon_0\log_2n$; this is positive for large $N$, as $\kappa$ is a constant. With $M=2^N$ and $B\ge1$, the second and third terms of Lemma~\ref{lem:qbpr} are together at most $4.5\cdot2^NB/Q\le5\cdot2^NB/Q\le2^{-\kappa N}$. So the second, third and last terms of Lemma~\ref{lem:qbpr} together are at most $2\cdot2^{-\kappa N}\le2^{-(a_1+2)N}$.

Suppose that $C^*_N\cap\mathcal T_3[N^c]=\emptyset$ for infinitely many $N$. At each such large $N$, the circuit for $C^*_N$ rejects the truth table of every $F$, and accepts that of $\psi$ with probability at least $2^{-a_1N}$. The oracle circuit that runs that circuit on the answers at all $2^N$ points, one oracle gate for each point, has at most $2^{b_1N}+2^N$ gates and $M=2^N$ queries, with advantage at least $2^{-a_1N}$. By Lemma~\ref{lem:qbpr}, some circuit with at most $2^{b_1N}+2^N\cdot\poly(N)\le2^{(b_1+2)N}$ gates distinguishes RLWE samples at $P_\kappa(N)$ from uniform with advantage at least $(2^{-a_1N}-2^{-(a_1+2)N})/(2N)\ge2^{-(a_1+1)N}$. As $n^{\varepsilon_0}\ge\kappa N\ge(\max(a_1,b_1)+4)N$, this circuit has fewer than $2^{n^{\varepsilon_0}}$ gates and advantage above $2^{-n^{\varepsilon_0}}$, contrary to SR$[\varepsilon_0]$ for large $N$.

(i) If $(C_N)$ is P/poly-natural, with $(C^*_N)$ as in the definition, choose $f_N\in C^*_N\cap\mathcal T_3[N^{c_1}]$ for all large $N$; then $(f_N)\in\mathcal T_3$ and $f_N\in C_N$, so $(C_N)$ is not useful against $\mathcal T_3$, nor against any larger class. (ii) is (i) for the depth-$3$ class in question.
\end{proof}

Vardi and Shamir write that a separation between threshold circuits of depth $3$ and some $k>3$ ``is a longstanding open problem (although there is no known natural-proof barrier in this case)''~\cite[p.~2]{VS20}; Corollary~\ref{cor:nat} gives one under Assumption~\ref{ass:i}. For ReLU networks it moves the barrier they note for depth separations ``with $k\geq6$''~\cite[Remark~3.4]{VS20} to $k=5$ under Assumption~\ref{ass:i} (their depth counts layers, the output included, so $k=5$ means four hidden layers, while Corollary~\ref{cor:cgkm} counts hidden layers): by~\cite[Thms.~3.3, 3.4]{VS20}, under their hypotheses on the input distribution, such a separation would give a function without polynomial-size depth-$3$ threshold circuits. Corollary~\ref{cor:nat} bars a P/poly-natural proof of that Boolean lower bound; this is the sense in which the barrier moves to $k=5$. Before, a barrier was known at threshold depth $4$, from the depth-$4$ functions of Naor and Reingold and of Krause and Lucks~\cite[p.~2 and Remark~3.5]{VS20}, and for quasi-polynomial-size $\mathrm{OR}\circ\mathrm{THR}\circ\mathrm{AND}$ circuits~\cite[p.~3]{Wil14}.

\paragraph{Two consequences.} Fix $\varepsilon>0$ and $c\ge1$. \emph{Hypothesis $H_\varepsilon$}: for every sufficiently large input length $k$, with $n$ the least power of $2$ with $n\ge k^{1+\varepsilon}$, there are $r$, $t$ and primes $q_1<\dots<q_t$, computable in time polynomial in $k$ (Lemma~\ref{lem:primes}), satisfying the hypotheses of Corollary~\ref{cor:prf3} with this $c$, such that normal-form decision-RLWE$_{n,Q,\chi}$ is hard for adversaries running in time polynomial in $k$ (advantage negligible in $k$); the ratio is then $2^{\Theta(n^{1/(1+\varepsilon)}\log n)}$ (Remark~\ref{rem:dim}).

\begin{corollary}[ReLU networks with five hidden layers]\label{cor:cgkm}
Assume $H_\varepsilon$. Then there is no efficient learner that, given query access to an unknown function $f:\R^d\to\R$ computed by a ReLU network with $5$ hidden layers and polynomially many units in $d$, outputs a hypothesis $h$ with $\mathbb E_{z\sim\mathcal N(0,I_d)}[(h(z)-f(z))^2]\le1/16$.
\end{corollary}

\begin{proof}
Chen, Gollakota, Klivans and Meka prove: if a family of pseudorandom functions $\{0,1\}^d\to\{0,1\}$ is implemented by ReLU networks with $L$ hidden layers and $\poly(d)$ units, then no efficient learner of this kind exists for networks with $L+2$ hidden layers~\cite[Thm.~6.1]{CGKM22}. Since $[z\ge0]=\mathrm{ReLU}(z+1)-\mathrm{ReLU}(z)$ for integers $z$, the polynomial-size $\MAJ\circ\MAJ\circ\MAJ$ circuits of Corollary~\ref{cor:prf3} (with $d=k$) are ReLU networks with $3$ hidden layers and $\poly(d)$ units; take $L=3$.
\end{proof}

\begin{corollary}[Near-linear size at every depth $D\ge7$]\label{cor:fly}
Assume $H_\varepsilon$, and let $\phi=(1+\sqrt5)/2$. Then for every constant $D\ge7$ there is a pseudorandom function family (secure against probabilistic polynomial-time adversaries, as in~\cite[Def.~4.6]{FLY21}) computed by threshold circuits of depth $D$ with $N^{1+O(\phi^{-D})}$ wires, $N$ the input length.
\end{corollary}

\begin{proof}
Fan, Li and Yang prove: if a pseudorandom function is computable by polynomial-size threshold circuits of depth $d_0$, then for any $d\ge4$ there is one computable by threshold circuits of size $n^{1+O(\phi^{-d})}$ and depth $d+d_0$~\cite[Cor.~7.2]{FLY21}, size counting wires~\cite[Sect.~4.2]{FLY21}. Under $H_\varepsilon$ the family of Corollary~\ref{cor:prf3} has $d_0=3$, and it is weakly uniform as~\cite[Def.~4.11 and Sect.~4.6]{FLY21} require: keys are sampled in polynomial time (paragraph `Sampling' in Section~\ref{sec:prelim}), and the circuit of Corollary~\ref{cor:prf3}(i) is built from the key in polynomial time (discrete logarithms modulo polynomially bounded primes, the Chinese-remainder map, Lemma~\ref{lem:GK}). Take $d=D-3$, and note $\phi^{-(D-3)}=\phi^3\phi^{-D}$.
\end{proof}

\section*{Status}
This is version 3 (December 2026) of a record on the preprint server Hexagon (hexagonmath.org), whose identifier is hexagon:2612.02968. Version 1, hexagon:2612.02968v1, was posted on 16 December 2026, and version 2, hexagon:2612.02968v2, on 24 December 2026. Each version also has a copy on Zenodo. No machine-checked formal proof accompanies this version.

Version 3 makes the following changes.
\begin{itemize}[label=$\bullet$]
\item Theorem~\ref{thm:A}(ii): the layer-2 sums are read in centered form (residues taken in $(-q_j/2,q_j/2)$ instead of $[0,q_j)$). This halves the bound on the layer-2 gate count, from $n^2pt(q_t-1)^2$ to $n^2pt(q_t-1)^2/2$, and divides the weight bound by $4$, from $Q(q_t-1)^2$ to $Q(q_t-1)^2/4$. The layer-2 gates are now stated as the proof uses them, as [linear form $\ge$ integer threshold], with thresholds of absolute value less than $Qtn(q_t-1)^2/2$.
\item The one-output-bit layer-2 count after the proof of Theorem~\ref{thm:A} and in Corollary~\ref{cor:prf3}(i) is halved, from $2tn(q_t-1)^2$ to $tn(q_t-1)^2$.
\item The constant of Lemma~\ref{lem:primes} drops from $18$ to $16$.
\item In Lemma~\ref{lem:qbpr} the error term $8M\lfloor B\rfloor/Q$ becomes $4M\lfloor B\rfloor/Q$, and the failure term changes as follows:
\[
\min(2^N,2M)\,nN^2e^{-\pi\vartheta^2}\quad\text{becomes}\quad\min\bigl(2^NN(N+3)/4,\,MN(N+1)\bigr)\,n\,e^{-\pi\vartheta^2}.
\] In the proof, the hybrid argument no longer stops the adversary at a bad event, and the failure events of the error-growth step are counted again. The statement now says that each oracle gate queries a fixed point, as the proof and Corollary~\ref{cor:nat} use (versions~1 and~2 said only that the circuit queries a fixed set of points).
\item The circuits of the paragraph `Majority circuits in $\mathcal T_3$' are placed in $\mathcal T_3[S]$ instead of $\mathcal T_3[S+1]$.
\item Steps are added to the proofs of Theorem~\ref{thm:A}, Lemma~\ref{lem:primes} and Corollary~\ref{cor:nat}, the proof of Lemma~\ref{lem:qbpr} is set out in labeled steps, and the abstract states that $n$ is a power of $2$ and that $2\le\ell\le\poly(n)$.
\end{itemize}
Version 2 lowered the bound on the layer-2 gate count of Theorem~\ref{thm:A}(ii) to $n^2pt(q_t-1)^2$ and its weight bound to $Q(q_t-1)^2$, the constant of Lemma~\ref{lem:primes} from $24$ to $18$, two error terms of Lemma~\ref{lem:qbpr} (to $8M\lfloor B\rfloor/Q$, and to $\min(2^N,2M)\,nN^2e^{-\pi\vartheta^2}$) and the one-output-bit layer-2 count after the proof of Theorem~\ref{thm:A} and in Corollary~\ref{cor:prf3}(i). It also stated in the abstract the circuit size as polynomial in $n$, $k$ and the number of primes and the modulus-to-noise ratio as within the explicit bounds of Corollary~\ref{cor:prf3}, gave the weight and threshold bounds of Corollary~\ref{cor:prf3}(i) with the first layer included, made the sampling of the noise parameter explicit in the paragraph `Sampling', and added steps to the proofs of Theorem~\ref{thm:A} and Corollary~\ref{cor:prf3}(i).

No other statement changes.

Corrections are posted as new versions of this Hexagon record.

\section*{AI use statement}
This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Task & AI used\\
\hline
Asking the research question & No\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author posed the question of a depth-3 pseudorandom function, directed the work and is responsible for this note. Anthropic's Claude Opus 5.5, through Claude Code, found and proved the results and drafted the text. Claude Sonnet 5.5 searched the literature, ran computations, read drafts for readability and scope, and helped draft the text. Separate Claude agents re-derived the main results, read the cited theorems at their pages, and rebuilt the circuits with their own programs, evaluating them for ring dimension at most $8$ on every input of the tested lengths (up to $12$ bits) without mismatch. They also checked the centered layer-2 sums of version~3 by program on every slot vector, for three choices of ring dimension at most $4$ and small primes; their corrections were applied. OpenAI models, through Codex, read drafts: gpt-6.2-sol drafts of versions~1 and~2 and gpt-6.2-astra a draft of version~3; the errors they found were repaired. A Google Gemini model, reading version~1, proposed the sharper constants of version~2, which Claude Opus 5.5 proved; reading version~2, it proposed the sharper constants of version~3 and its shorter proof of Lemma~\ref{lem:qbpr}, and Claude Opus 5.5 re-derived both; reading version~3, it proposed three remarks on sharper constants, which were checked. These agent checks are not peer review.


{\small
\begin{thebibliography}{99}
\setlength{\itemsep}{0pt}
\bibitem{AGS21} S.~Arunachalam, A.~B.~Grilo and A.~Sundaram, \emph{Quantum hardness of learning shallow classical circuits}, SIAM J.\ Comput.\ 50(3) (2021), 972--1013; arXiv:1903.02840.
\bibitem{BPR12} A.~Banerjee, C.~Peikert and A.~Rosen, \emph{Pseudorandom functions and lattices}, Advances in Cryptology -- EUROCRYPT 2012, LNCS 7237, Springer, 2012, 719--737; IACR ePrint 2011/401 (version of 29 September 2011; numbering as in this version).
\bibitem{BIPSW18} D.~Boneh, Y.~Ishai, A.~Passel\`egue, A.~Sahai and D.~J.~Wu, \emph{Exploring crypto dark matter: new simple PRF candidates and their applications}, Theory of Cryptography (TCC 2018), Part II, LNCS 11240, Springer, 2018, 699--729.
\bibitem{BR17} A.~Bogdanov and A.~Rosen, \emph{Pseudorandom functions: three decades later}, IACR ePrint 2017/652, 2017.
\bibitem{CGKM22} S.~Chen, A.~Gollakota, A.~R.~Klivans and R.~Meka, \emph{Hardness of noise-free learning for two-hidden-layer neural networks}, Advances in Neural Information Processing Systems 35 (NeurIPS 2022); arXiv:2202.05258v3 (page and corollary numbers as in this version; Corollary~5.3 there is Corollary~4.3 of the proceedings version).
\bibitem{DKSS08} A.~De, P.~P.~Kurur, C.~Saha and R.~Saptharishi, \emph{Fast integer multiplication using modular arithmetic}, Proc.\ 40th ACM Symposium on Theory of Computing (STOC 2008); arXiv:0801.1416v3 (numbering as in this version).
\bibitem{FLY21} J.~Fan, J.~Li and T.~Yang, \emph{The exact complexity of pseudorandom functions and tight barriers to lower bound proofs}, ECCC TR21-125, 2021 (STOC 2022).
\bibitem{GHR92} M.~Goldmann, J.~H{\aa}stad and A.~Razborov, \emph{Majority gates vs.\ general weighted threshold gates}, Comput.\ Complexity 2 (1992), 277--300.
\bibitem{GK98} M.~Goldmann and M.~Karpinski, \emph{Simulating threshold circuits by majority circuits}, SIAM J.\ Comput.\ 27(1) (1998), 230--246; preliminary version Proc.\ 25th ACM STOC (1993); page numbers refer to the authors' preprint of the journal version.
\bibitem{Kar24} A.~Karchmer, \emph{Distributional PAC-learning from Nisan's natural proofs}, Proc.\ 15th Innovations in Theoretical Computer Science Conference (ITCS 2024), LIPIcs 287, 68; full version arXiv:2310.03641 (numbering as in this version).
\bibitem{Kha93} M.~Kharitonov, \emph{Cryptographic hardness of distribution-specific learning}, Proc.\ 25th ACM Symposium on Theory of Computing (STOC 1993), 372--381.
\bibitem{KOS02} A.~R.~Klivans, R.~O'Donnell and R.~A.~Servedio, \emph{Learning intersections and thresholds of halfspaces}, Proc.\ 43rd IEEE FOCS (2002), 177--186; J.\ Comput.\ System Sci.\ 68(4) (2004), 808--840.
\bibitem{KS09} A.~R.~Klivans and A.~A.~Sherstov, \emph{Cryptographic hardness for learning intersections of halfspaces}, J.\ Comput.\ System Sci.\ 75(1) (2009), 2--12; FOCS 2006; ECCC TR06-057 (numbering and pages as in this version).
\bibitem{KL00} M.~Krause and S.~Lucks, \emph{On learning versus distinguishing and the minimal hardware complexity of pseudorandom function generators}, ECCC TR00-014, 2000.
\bibitem{KL01a} M.~Krause and S.~Lucks, \emph{On the minimal hardware complexity of pseudorandom function generators}, Proc.\ STACS 2001, LNCS 2010, Springer, 2001, 419--430.
\bibitem{KL01b} M.~Krause and S.~Lucks, \emph{Pseudorandom functions in $\mathrm{TC}^0$ and cryptographic limitations to proving lower bounds}, Comput.\ Complexity 10(4) (2001), 297--313.
\bibitem{LLL82} A.~K.~Lenstra, H.~W.~Lenstra, Jr.\ and L.~Lov\'asz, \emph{Factoring polynomials with rational coefficients}, Math.\ Ann.\ 261 (1982), 515--534.
\bibitem{Lin44} Yu.~V.~Linnik, \emph{On the least prime in an arithmetic progression. I. The basic theorem; II. The Deuring--Heilbronn phenomenon}, Rec.\ Math.\ (Mat.\ Sbornik) N.S.\ 15(57) (1944), 139--178 and 347--368.
\bibitem{LPR13} V.~Lyubashevsky, C.~Peikert and O.~Regev, \emph{On ideal lattices and learning with errors over rings}, J.\ ACM 60(6) (2013), Article 43; preliminary version EUROCRYPT 2010.
\bibitem{NR04} M.~Naor and O.~Reingold, \emph{Number-theoretic constructions of efficient pseudo-random functions}, J.\ ACM 51(2) (2004), 231--262.
\bibitem{Pei16} C.~Peikert, \emph{A decade of lattice cryptography}, Found.\ Trends Theor.\ Comput.\ Sci.\ 10(4) (2016), 283--424; IACR ePrint 2015/939.
\bibitem{RR97} A.~A.~Razborov and S.~Rudich, \emph{Natural proofs}, J.\ Comput.\ System Sci.\ 55(1) (1997), 24--35; ECCC TR94-010 (numbering as in this version).
\bibitem{Reg09} O.~Regev, \emph{On lattices, learning with errors, random linear codes, and cryptography}, J.\ ACM 56(6) (2009), Article 34; preliminary version STOC 2005.
\bibitem{SRK92} K.-Y.~Siu, V.~Roychowdhury and T.~Kailath, \emph{Computing with almost optimal size neural networks}, Advances in Neural Information Processing Systems 5 (NIPS 1992), 19--26.
\bibitem{VS20} G.~Vardi and O.~Shamir, \emph{Neural networks with small weights and depth-separation barriers}, Advances in Neural Information Processing Systems 33 (NeurIPS 2020); arXiv:2006.00625.
\bibitem{Wil14} R.~Williams, \emph{New algorithms and lower bounds for circuits with linear threshold gates}, Proc.\ 46th ACM Symposium on Theory of Computing (STOC 2014); Theory Comput.\ 14 (2018), Article 17; arXiv:1401.2444.
\end{thebibliography}
}
\end{document}